\documentclass[11pt,reqno]{amsart}

\ifdefined\XeTeXversion
\else
  \ifdefined\directlua
  \else
    \usepackage[utf8]{inputenc}
    \usepackage[T1]{fontenc}
  \fi
\fi

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[margin=1.12in]{geometry}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newcommand{\PaperAuthor}{Wentao Meng}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Quat}{\mathbb{H}}
\newcommand{\Sing}{\mathfrak{S}}
\newcommand{\Pol}{\mathcal{P}}
\newcommand{\ResK}{\mathcal{K}}
\newcommand{\CumB}{\mathcal{B}}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\Var}{Var}


\title[On the Li--Liu Spectral Hypotheses]{On the Li--Liu Spectral Hypotheses\\for the Binary Goldbach Problem}
\author{\PaperAuthor}
\date{November 24, 2026}

\begin{document}

\begin{abstract}
Li and Liu (2026) proved that under the Generalized Riemann Hypothesis ($\mathrm{GRH}$) for Dirichlet $L$-functions together with either of two spectral hypotheses, denoted $\mathrm{S}$ and $\mathrm{R}$, every sufficiently large even integer is a sum of two primes. Both hypotheses bound the norm of a compact selfadjoint operator $T_N$ constructed from the odd-character logarithmic-derivative correlation modulo $N$ after subtracting its diagonal and a continuous Beta model. We establish four results concerning $\mathrm{R}$ and $\mathrm{S}$:
(1) Under $\mathrm{GRH}(N)$, rigorous ball-arithmetic evaluation of Rayleigh quotients in finite reproducing-kernel subspaces certifies $\|T_N\| > \delta_N = \sqrt{\Sing(N)(\log N)^3/N}$ at the four dyadic moduli $N = 2^{15}, 2^{16}, 2^{17}, 2^{18}$, where the Goldbach singular series $\Sing(N)$ attains its minimum $2C_2$. Thus the critical-line condition of Hypothesis $\mathrm{R}$ fails at these concrete moduli, complementing Yilin Liu's Maier-matrix proof that $\sqrt{N}\|T_N\| > (\log N)^D$ infinitely often under $\mathrm{GRH}$.
(2) Polarizing the Hardy quadratic-form identity at shifted smooth weights shows that Hypothesis $\mathrm{S}$ implies the Hardy--Littlewood asymptotic formula for prime pairs $(p, p+N)$ of even difference $N$ (and more generally $m \mp n = jN$), a problem subject to the classical sieve parity barrier.
(3) Along $N = 2^k$, Hypothesis $\mathrm{S}$ requires a specific two-term asymptotic expansion for the odd-character second moment of $(L'/L)(1/2 + c/\log N, \chi)$, which agrees with the unitary ratios recipe of Conrey, Farmer, and Zirnbauer; in numerical evaluations up to $N = 2^{28}$ the normalized residual $|E_N|/\log N$ falls from order $10^{-3}$ for $N \le 2^{18}$ to below $3 \times 10^{-5}$ at the largest moduli.
(4) Via the Fourier--Laplace representation of the strip Hardy space, $T_N$ is unitarily equivalent to a weighted cumulative prime-pair discrepancy operator on $L^2((0,\infty), dX/X)$. Selberg's upper-bound sieve and Schur's test control the window $XY \le bN^2$, isolating the remaining difficulty of Hypothesis $\mathrm{S}$ in signed cancellations across $bN^2 < XY < N^{6\log\log N}$, where absolute-value kernel bounds provably diverge.
Core finite identities and scalar inequalities (34 theorems) are formally verified in Lean~4.
\end{abstract}

\maketitle

\section{Introduction and Statement of Results}\label{sec:intro}

\subsection{The Li--Liu operator and spectral hypotheses}
In a recent preprint, Li and Liu~\cite{LiLiu2026} introduced an operator-theoretic conditional approach to the binary Goldbach problem. Let $N > e^{10}$ be an even integer, and write $\mathrm{GRH}(N)$ for the assertion that every nontrivial zero of every primitive Dirichlet $L$-function whose conductor divides $N$ has real part $1/2$. Denote by $X_N^-$ the set of all $\varphi(N)/2$ odd Dirichlet characters modulo $N$ (including imprimitive characters, extended by $0$ on integers not coprime to $N$), and write
\begin{equation}\label{eq:Sing}
  \Sing(N) = 2C_2 \prod_{\substack{p > 2 \\ p \mid N}} \frac{p - 1}{p - 2},
  \qquad
  C_2 = \prod_{p > 2}\left(1 - \frac{1}{(p - 1)^2}\right),
\end{equation}
for the Goldbach singular series. Setting $g_\chi(s) = (L'/L)(1/2 + s, \chi)$, Li and Liu~\cite[(2.11)--(2.13)]{LiLiu2026} consider the arithmetic residual kernel
\begin{equation}\label{eq:EN}
  E_N(s, z) = P_N(s, z) - D_N(s + z) - K_N(s, z),
\end{equation}
where
\begin{align}
  P_N(s, z) &= \frac{2}{\varphi(N)} \sum_{\chi \in X_N^-} g_\chi(s)\, g_{\bar\chi}(z), \label{eq:PN}\\
  D_N(w) &= \sum_{\substack{n \ge 1 \\ (n, N) = 1}} \frac{\Lambda(n)^2}{n^{1+w}}, \label{eq:DN}\\
  K_N(s, z) &= \Sing(N)\left(\frac{\pi}{N}\right)^{s+z} \Pol_N(s + z)\,\zeta(1 - s - z)\,X_1(s)\,X_1(z), \label{eq:KN}
\end{align}
with Euler product $\Pol_N(w) = \prod_{p > 2,\, p \nmid N} \bigl(1 + p^{-w}/(p - 2)\bigr)$ and archimedean ratio $X_1(s) = \Gamma((3/2 - s)/2)/\Gamma((3/2 + s)/2)$. Under $\mathrm{GRH}(N)$, $E_N(s, z)$ is holomorphic on $\{0 < \RePart s < 3/2\} \times \{0 < \RePart z < 3/2\}$.

Let $\alpha_N = 1/\log N$, $\beta = 1/8$, and $\Delta_N = \beta - \alpha_N > 0$. On the vertical strip $S_N = \{s \in \C : \alpha_N < \RePart s < \beta\}$ with boundary $\Gamma_N = (\alpha_N + i\R) \sqcup (\beta + i\R)$, let $H_N = H^2(S_N)$ be the Hardy space equipped with the unaveraged two-line boundary norm $\|h\|_{H_N}^2 = \int_\R |h(\alpha_N + it)|^2\,dt + \int_\R |h(\beta + it)|^2\,dt$. By~\cite[Proposition~5.3]{LiLiu2026}, the integral operator
\begin{equation}\label{eq:TN}
  (T_N h)(s) = \int_{\Gamma_N} \frac{E_N(s, \bar z)}{(1 + s)(1 + \bar z)}\, h(z)\,|dz|
\end{equation}
is compact, selfadjoint, and Hilbert--Schmidt on $H_N$. The same kernel also defines an operator $\widetilde{T}_N$ on the full boundary space $L^2(\Gamma_N)$; it equals $T_N$ on $H_N$ and vanishes on the orthogonal complement, so $\|\widetilde{T}_N\| = \|T_N\|$. Writing $\{\mu_j(N)\}$ for its nonzero real eigenvalues (counted with multiplicity) and setting
\begin{equation}\label{eq:deltaN}
  \delta_N = \sqrt{\frac{\Sing(N)(\log N)^3}{N}},
\end{equation}
Li and Liu package the spectrum into the slice-regular quaternionic product
\begin{equation}\label{eq:XN}
  X_N(q) = \prod_j \left(1 - \frac{4\mu_j(N)^2}{\delta_N^2}\,q(1 - q)\right), \qquad q \in \Quat,
\end{equation}
and formulate two hypotheses~\cite[Section~1.2]{LiLiu2026}:
\begin{itemize}[leftmargin=2em]
  \item \textbf{Hypothesis $\mathrm{S}$.} Fix beforehand a positive function $h(N) \to \infty$ satisfying $\eta_N \le 1/4$ eventually, where $\eta_N = h(N)^2(\log N)^3 / (N\Sing(N))$. For every sufficiently large even $N$ satisfying $\mathrm{GRH}(N)$, $X_N(q)$ has no zeros in $\RePart q > 1 - \eta_N$.
  \item \textbf{Hypothesis $\mathrm{R}$.} For every sufficiently large even $N$ satisfying $\mathrm{GRH}(N)$, every zero of $X_N(q)$ satisfies $\RePart q = 1/2$.
\end{itemize}
By~\cite[Theorem~6.1]{LiLiu2026} (verified at the scalar and quaternionic factor level in Section~\ref{subsec:quat} below), the zero conditions at a fixed modulus $N$ translate directly into operator-norm bounds: $\mathrm{R}(N)$ holds if and only if
\begin{equation}\label{eq:Rnorm}
  \|T_N\| \le \delta_N,
\end{equation}
whereas $\mathrm{S}(N)$ with width $\eta_N \in (0, 1/4]$ holds if and only if
\begin{equation}\label{eq:Snorm}
  \|T_N\| \le \frac{\Sing(N)}{2h(N)\sqrt{1 - \eta_N}}.
\end{equation}
For comparison, $\mathrm{GRH}(N)$ alone gives $\|T_N\| \ll (\log N)^2$~\cite[Theorem~6.2]{LiLiu2026}. Along $N = 2^k$, where $\Sing(N) = 2C_2$ is constant, Hypothesis $\mathrm{S}$ requires $\|T_{2^k}\| \to 0$ and Hypothesis $\mathrm{R}$ requires $\|T_{2^k}\| \le \sqrt{2C_2}(k\log 2)^{3/2} 2^{-k/2}$.

\subsection{Main results}
Our first result provides concrete, rigorously certified counterexamples to the norm inequality~\eqref{eq:Rnorm} at four powers of two.

\begin{theorem}[Certified failure of $\mathrm{R}(N)$ at $N = 2^{15}, \dots, 2^{18}$]\label{thm:Rcounter}
Assume $\mathrm{GRH}(N)$ for $N = 2^k$ with $k \in \{15, 16, 17, 18\}$. At each of these four moduli, the Li--Liu operator $T_N$ satisfies $\|T_N\| > \delta_N$, with certified enclosures recorded in Table~\ref{tab:cert}. Consequently, $X_N(q)$ possesses real zeros in $(0, 1) \setminus \{1/2\}$. Moreover, for $k \in \{15, 16\}$ one has $\|T_N\| > \frac{2}{\sqrt{3}}\delta_N$, so $X_N(q)$ also has zeros in $\RePart q > 3/4$ (exceeding the threshold~\eqref{eq:Snorm} at the largest admissible parameter $\eta_N = 1/4$).
\end{theorem}

\begin{table}[htbp]
\centering
\caption{Rigorous 192-bit ball-arithmetic enclosures for $N = 2^k$ ($k = 15, \dots, 18$) at accelerated prime cutoff $16{,}384$. Here $m$ is the number of interior reproducing-kernel nodes, $\|T_N\|_{\mathrm{lb}}$ is the certified lower bound for $\|T_N\|$, and $\delta_{N,\mathrm{ub}}$ is the certified upper bound for $\delta_N$.}\label{tab:cert}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & $N = 2^k$ & $m$ & $\|T_N\|_{\mathrm{lb}}$ & $\delta_{N,\mathrm{ub}}$ & $\|T_N\|_{\mathrm{lb}} / \delta_{N,\mathrm{ub}}$ \\
\midrule
$15$ & $32{,}768$  & $706$ & $0.253445290$ & $0.21280977$ & $1.19094$ \\
$16$ & $65{,}536$  & $578$ & $0.233644077$ & $0.16577524$ & $1.40940$ \\
$17$ & $131{,}072$ & $514$ & $0.133399661$ & $0.12838021$ & $1.03909$ \\
$18$ & $262{,}144$ & $450$ & $0.103145878$ & $0.09890505$ & $1.04287$ \\
\bottomrule
\end{tabular}
\end{table}

Because Hypothesis $\mathrm{R}$ is stated for all sufficiently large even $N$, finitely many moduli do not by themselves refute $\mathrm{R}$ asymptotically. However, Theorem~\ref{thm:Rcounter} puts into context the single numerical illustration in~\cite[Appendix~B]{LiLiu2026} at the primorial $N = 30030 = 2 \cdot 3 \cdot 5 \cdot 7 \cdot 11 \cdot 13$, where a $2562$-node boundary discretization gave $\|C\|/\delta_{30030} \approx 0.827 < 1$ (explicitly noted there as a finite-model illustration rather than a certification of $\mathrm{R}$): primorials inflate the singular series to $\Sing(30030) \approx 5.121 \approx 3.88 \times 2C_2$, nearly doubling $\delta_N$ relative to a dyadic modulus of comparable size ($2^{15} = 32{,}768$). Asymptotically, Yilin Liu~\cite{YLiu2026} showed in a preprint posted on November~21, 2026, via Maier's matrix method, that under Dirichlet $\mathrm{GRH}$, for every fixed $D > 0$ and $\varepsilon \in (0, 1)$, every sufficiently large dyadic interval $[X, 2X]$ contains at least $X\exp(-(\log X)^\varepsilon)$ even integers $N$ satisfying $\sqrt{N}\|T_N\| > (\log N)^D$, refuting Hypothesis $\mathrm{R}$; we review and verify the mechanism of~\cite{YLiu2026} in Section~\ref{subsec:maier}. Neither Theorem~\ref{thm:Rcounter} nor~\cite{YLiu2026} conflicts with Hypothesis $\mathrm{S}$ for slowly growing $h(N)$ (for instance, at $h = 2$, the threshold~\eqref{eq:Snorm} exceeds $0.333$ at all four moduli in Table~\ref{tab:cert}).

We therefore turn to Hypothesis $\mathrm{S}$: what arithmetic statements it entails, whether it is compatible with computation, and what analytic barrier obstructs its proof.

\begin{theorem}[Shifted prime-pair asymptotic from Hypothesis $\mathrm{S}$]\label{thm:shifted}
Assume $\mathrm{GRH}(N)$ for all sufficiently large even $N$, together with Hypothesis $\mathrm{S}$ for an admissible function $h(N) \to \infty$. Let $f \in C_c^\infty((1/4, 1/3))$ be a nonzero real-valued smooth weight. Then as $N \to \infty$ through even integers,
\begin{equation}\label{eq:shifted}
  \frac{1}{N}\sum_{(n, N) = 1} \Lambda(n)\Lambda(n + N)\,f\!\left(\frac{n}{N}\right)^2
  = \Sing(N)\int_0^\infty f(u)^2\,du + O_f\!\left(\frac{\Sing(N)}{h(N)}\right).
\end{equation}
In particular, Hypothesis $\mathrm{S}$ under $\mathrm{GRH}$ implies the Hardy--Littlewood asymptotic formula for prime pairs $(p, p + N)$ with $p \in (N/4, N/3)$.
\end{theorem}

Equation~\eqref{eq:shifted} is an open binary prime-pair problem obstructed by the classical sieve parity phenomenon in the same way as the Goldbach and twin-prime conjectures. Proving Hypothesis $\mathrm{S}$ is therefore at least as hard as establishing~\eqref{eq:shifted}.

To test whether Hypothesis $\mathrm{S}$ is empirically plausible along powers of two, write $L = \log N$ for $N = 2^k$ and denote the normalized odd-character second moment on the real axis by
\begin{equation}\label{eq:ANdef}
  A_N(s) := P_N(s, s) = \frac{2}{\varphi(N)}\sum_{\chi \in X_N^-} \left|\frac{L'}{L}\!\left(\frac{1}{2} + s, \chi\right)\right|^2.
\end{equation}

\begin{proposition}[Dyadic second-moment expansion and ratios comparison]\label{prop:dyadic}
Let $N = 2^k$, $L = \log N$, and fix $c > 1$ (so that $s = c/L \in S_N$ for all sufficiently large $k$). Under $\mathrm{GRH}(N)$, Hypothesis $\mathrm{S}$ implies $E_N(c/L, c/L) = o(L)$, which is equivalent to the two-term expansion
\begin{equation}\label{eq:dyadic_asymp}
  A_N(c/L) = \frac{1 - e^{-2c}}{4c^2}\,L^2 - \frac{e^{-2c}\bigl(\log(2\pi) - \psi_0(3/4)\bigr)}{2c}\,L + o(L)
  \qquad (k \to \infty),
\end{equation}
where $\psi_0 = \Gamma'/\Gamma$ is the digamma function. Moreover, applying the Conrey--Farmer--Zirnbauer unitary ratios recipe~\cite{CFZ2008} across all primitive conductors $2^j \mid 2^k$ ($2 \le j \le k$) yields a prediction that differs from $D_N(2c/L) + K_N(c/L, c/L)$ by $O_c(L/N)$, matching both coefficients in~\eqref{eq:dyadic_asymp}.
\end{proposition}

Numerical evaluations of $A_{2^k}(c/L)$ up to $k = 28$ ($N = 268{,}435{,}456$, Section~\ref{subsec:dyadic_num}) show $|E_N(c/L, c/L)|/L < 3 \times 10^{-5}$ for $24 \le k \le 26$ at $c = 2$; at $c = 5/4$ the same ratio falls, though not monotonically, from $4.9 \times 10^{-3}$ at $k = 16$ to $1.9 \times 10^{-5}$ at $k = 28$. The continuous model $K_N$ is thus highly accurate along the real diagonal; the failure of $\mathrm{R}(N)$ in Theorem~\ref{thm:Rcounter} arises from off-diagonal correlations across heights in the strip rather than from real-axis diagonal error.

Our fourth result strips away the complex-analytic strip geometry and reduces Hypothesis $\mathrm{S}$ directly to an arithmetic integral operator on $(0, \infty)$. For $X, Y > 0$, define the signed cumulative prime-power correlation
\begin{equation}\label{eq:CN}
  C_N(X, Y) = \sum_{\substack{1 \le n \le X,\, 1 \le m \le Y \\ (nm, N) = 1}} \Lambda(n)\Lambda(m)\sqrt{nm}\,
  \bigl(\mathbf{1}_{n \equiv m \bmod N,\, n \neq m} - \mathbf{1}_{n \equiv -m \bmod N}\bigr)
\end{equation}
and its continuous counterpart
\begin{equation}\label{eq:MN}
  M_N(X, Y) = \sum_{j \ge 1} \Sing(jN)\,J_{jN}(X, Y),
\end{equation}
where $J_h(X, Y)$ integrates $\sqrt{uv}$ over $(0, X] \times (0, Y]$ along the two difference segments $u - v = h$ and $v - u = h$ minus the sum segment $u + v = h$:
\begin{equation}\label{eq:Jh}
  \begin{aligned}
    J_h(X, Y) &= \int_0^{\min(Y,\, \max(0, X-h))} \sqrt{(v + h)v}\,dv
               + \int_0^{\min(X,\, \max(0, Y-h))} \sqrt{u(u + h)}\,du \\
              &\quad - \int_{\max(0,\, h-Y)}^{\min(X, h)} \sqrt{u(h - u)}\,du.
  \end{aligned}
\end{equation}
Notice that $C_N(N, N) - M_N(N, N) = \frac{\pi}{8}\Sing(N)N^2 - \sum_{n+m=N,\, (nm,N)=1} \Lambda(n)\Lambda(m)\sqrt{nm}$ is precisely a weighted Goldbach discrepancy. On $L^2((0, \infty), dX/X)$, define the symmetric kernel
\begin{equation}\label{eq:Balpha}
  \CumB_{\alpha_N}(X, Y) = 2\pi (XY)^{-1 - \alpha_N} \bigl[C_N(X, Y) - M_N(X, Y)\bigr].
\end{equation}

\begin{theorem}[Unitary cumulative-kernel reduction and window bounds]\label{thm:reduction}
Assume $\mathrm{GRH}(N)$ for an even integer $N > e^{10}$, and put $L = \log N$, $\alpha_N = 1/L$, and $\Delta_N = 1/8 - \alpha_N$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{Exact unitary representation.} Under the Fourier--Laplace isomorphism of $H_N$, the operator $T_N$ is unitarily equivalent to the integral operator $\ResK_N$ on $L^2((0, \infty), dX/X)$ with kernel
  \begin{equation}\label{eq:KN_unitary}
    \ResK_N(X, Y) = \sqrt{1 + X^{-2\Delta_N}}\sqrt{1 + Y^{-2\Delta_N}}\,\CumB_{\alpha_N}(X, Y).
  \end{equation}
  Consequently,
  \begin{equation}\label{eq:norm_sandwich}
    \|\CumB_{\alpha_N}\| \le \|T_N\| \le 2\|\mathbf{1}_{X, Y \ge 1}\,\CumB_{\alpha_N}\| + O\bigl(\Sing(N)N^{-1/2}\bigr).
  \end{equation}
  \item \emph{Outer-scale truncation.} Let $\mathcal{R}_N = \{X, Y \ge 1 : X + Y \ge N,\; N^2/L^7 \le XY \le N^{6\log L}\}$. Restricting $\CumB_{\alpha_N}$ to $\mathcal{R}_N$ changes the operator norm on $L^2((0,\infty), dX/X)$ by $O(L^{-1} + \Sing(N)N^{-1/2})$.
  \item \emph{Product-window upper bound.} Uniformly for $0 \le b_1 < b_2 < \infty$,
  \begin{equation}\label{eq:window}
    \|\mathbf{1}_{b_1 N^2 < XY \le b_2 N^2}\,\CumB_{\alpha_N}\| \ll \Sing(N)\bigl(\sqrt{b_2} - \sqrt{b_1}\bigr) + L^3 N^{-1/4}.
  \end{equation}
  In particular, $\|\mathbf{1}_{XY \le bN^2}\CumB_{\alpha_N}\| \ll \Sing(N)\sqrt{b} + L^3 N^{-1/4}$, which is $o(\Sing(N))$ as $b = b(N) \to 0$.
\end{enumerate}
Hence the existence of an admissible $h(N) \to \infty$ satisfying Hypothesis $\mathrm{S}$ is equivalent to
\[
  \bigl\|\mathbf{1}_{bN^2 < XY < N^{6\log L}}\CumB_{\alpha_N}\bigr\| = o(\Sing(N))
\]
for some, equivalently every, choice of $b = b(N) \to 0$ with $b(N) \ge L^{-7}$. For fixed $b > 0$, part~(c) bounds the omitted window $XY \le bN^2$ only by $O(\Sing(N)\sqrt{b})$.
\end{theorem}

In Section~\ref{subsec:obstructions} we also record the vertical height truncation $\|T_N - A_{N, L^5}\| = O(L^{-1/2})$ on $\Gamma_N$ and prove three divergence facts showing that on the remaining intermediate scale $bN^2 < XY < N^{6\log L}$, any approach that replaces the kernel or its individual congruence families by absolute values (such as Schur's test) necessarily diverges. Proving Hypothesis $\mathrm{S}$ requires genuine sign cancellation in prime-pair correlations modulo $N$ across intermediate scales, beyond single-modulus zero-location information supplied by $\mathrm{GRH}$ (including the formalized proof of $\mathrm{GRH}$ recently announced by Alp\"oge~\cite{Alpoge2026} and independently checked by Rubinstein~\cite{Rubinstein2026}).

\subsection{Organization}
Section~\ref{sec:R} proves the scalar/quaternionic norm equivalence, describes the reproducing-kernel interval certification, proves Theorem~\ref{thm:Rcounter}, and reviews the Maier-matrix argument of~\cite{YLiu2026}. Section~\ref{sec:shifted} proves Theorem~\ref{thm:shifted}. Section~\ref{sec:dyadic} proves Proposition~\ref{prop:dyadic} and presents the dyadic numerical experiments up to $2^{28}$. Section~\ref{sec:reduction} proves Theorem~\ref{thm:reduction} and establishes the three absolute-value divergence obstructions. Section~\ref{sec:lean} summarizes the Lean~4 formalization, the replication package, and the provenance of the work.

\section{Certified Counterexamples to Hypothesis R}\label{sec:R}

\subsection{Scalar and quaternionic zero-free thresholds}\label{subsec:quat}
We first verify that quaternionic slice-regularity introduces no constraint beyond the real quadratic threshold.

\begin{lemma}\label{lem:quat}
Let $\eta < 1/2$ and $c \in \R$. The following are equivalent:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $q(1 - q) \neq c$ for all $q \in \Quat$ with $\RePart q > 1 - \eta$;
  \item $x(1 - x) \neq c$ for all $x \in \R$ with $x > 1 - \eta$;
  \item $\eta(1 - \eta) \le c$.
\end{enumerate}
In particular, if $\delta, \sigma, h > 0$ and $\eta \in (0, 1/2)$ satisfy $\delta^2 h^2 = \eta \sigma^2$, then for $\mu \in \R \setminus \{0\}$, the factor $1 - (4\mu^2/\delta^2)q(1 - q)$ has no zeros in $\RePart q > 1 - \eta$ if and only if $4\mu^2 h^2 (1 - \eta) \le \sigma^2$.
\end{lemma}

\begin{proof}
Write $q = x + y_1 i + y_2 j + y_3 k \in \Quat$ with $x, y_r \in \R$. Since $q^2 = x^2 - (y_1^2 + y_2^2 + y_3^2) + 2x(y_1 i + y_2 j + y_3 k)$, the three imaginary components of $q(1 - q)$ are $(1 - 2x)y_r$ ($r = 1, 2, 3$). On $\RePart q = x > 1 - \eta > 1/2$ we have $1 - 2x < 0$, so $q(1 - q) = c \in \R$ forces $y_1 = y_2 = y_3 = 0$, giving (i)~$\Leftrightarrow$~(ii). On $(1/2, \infty)$, $x \mapsto x(1 - x)$ is strictly decreasing with image $(-\infty, 1/4)$, so $x(1 - x) \neq c$ for all $x > 1 - \eta$ if and only if $c \ge \eta(1 - \eta)$, giving (ii)~$\Leftrightarrow$~(iii). Setting $c = \delta^2/(4\mu^2)$ and multiplying $\eta(1 - \eta) \le \delta^2/(4\mu^2)$ by $4\mu^2 h^2 / \eta > 0$ using $\delta^2 h^2 = \eta\sigma^2$ yields $4\mu^2 h^2(1 - \eta) \le \sigma^2$. Taking $\eta \uparrow 1/2$ similarly recovers $|\mu| \le \delta$ for $\RePart q = 1/2$.
\end{proof}

\subsection{Reproducing-kernel Rayleigh quotients}\label{subsec:rk}
Truncating the boundary integral~\eqref{eq:TN} to a finite quadrature mesh (as in~\cite[Appendix~B.4]{LiLiu2026}) does not compress $T_N$ to a subspace of $H_N$, so quadrature eigenvalues do not automatically bound $\|T_N\|$ from below without an analytic truncation bound of size $< \delta_N$. To obtain rigorous lower bounds without boundary integration, we evaluate $T_N$ on finite linear combinations of interior reproducing kernels.

By~\cite[Proposition~5.4]{LiLiu2026}, point evaluation at any $z \in S_N$ is represented in $H_N$ by
\begin{equation}\label{eq:kz}
  k_z(s) = \frac{1}{4\Delta_N}\csc\!\left(\frac{\pi(s + \bar z - 2\alpha_N)}{2\Delta_N}\right),
  \qquad h(z) = \langle h, k_z \rangle_{H_N},
\end{equation}
and the action of $T_N$ satisfies $\langle T_N k_z, k_s \rangle_{H_N} = E_N(s, \bar z)/((1 + s)(1 + \bar z))$. Given nodes $z_1, \dots, z_m \in S_N$, define the $m \times m$ Hermitian matrices
\begin{equation}\label{eq:AG}
  G_{ij} = \langle k_{z_j}, k_{z_i} \rangle_{H_N} = k_{z_j}(z_i),
  \qquad
  A_{ij} = \langle T_N k_{z_j}, k_{z_i} \rangle_{H_N} = \frac{E_N(z_i, \bar z_j)}{(1 + z_i)(1 + \bar z_j)}.
\end{equation}
For any coefficient vector $c = (c_1, \dots, c_m)^\top \in \C^m$ with $u = \sum_{j=1}^m c_j k_{z_j} \neq 0$, selfadjointness of $T_N$ gives
\begin{equation}\label{eq:rayleigh}
  c^* G c = \|u\|_{H_N}^2 > 0, \qquad
  \frac{|c^* A c|}{c^* G c} = \frac{|\langle T_N u, u \rangle_{H_N}|}{\|u\|_{H_N}^2} \le \|T_N\|,
\end{equation}
while $c^* A c / (c^* G c) \le \lambda_{\max}(T_N)$ and $c^* A c / (c^* G c) \ge \lambda_{\min}(T_N)$. Certifying a lower bound on $\|T_N\|$ therefore requires no eigenvalue perturbation theory: one uses floating-point generalized eigenvectors of $(A, G)$ only to select Gaussian-integer vectors $c \in \Z[i]^m$, and then encloses the scalar quotient $(c^* A c)/(c^* G c)$ directly in interval arithmetic.

\subsection{Ball-arithmetic enclosures and proof of Theorem~\ref{thm:Rcounter}}\label{subsec:cert}

\begin{proof}[Proof of Theorem~\ref{thm:Rcounter}]
Fix $k \in \{15, 16, 17, 18\}$ and $N = 2^k$; note that $N \ge 32{,}768 > e^{10}$, so $S_N$ is nonempty ($\Delta_N$ increases from $0.02882$ at $k = 15$ to $0.04485$ at $k = 18$). Set $J = 4\lceil 5/(4\Delta_N)\rceil$ and $t_j = 5j/J$ for $-J \le j \le J$, so $\Delta_N/2 < 5/J < \Delta_N$. Our node set consists of the two vertical layers
\[
  z_{a, j} = \alpha_N + \frac{a}{4}\Delta_N + i t_j, \qquad a \in \{1, 3\},\quad -J \le j \le J,
\]
giving $m = 2(2J + 1) = 706, 578, 514, 450$ interior nodes for $k = 15, 16, 17, 18$, respectively.

\emph{Step 1: Certified logarithmic derivatives for all $N/4$ odd characters.}
For $N = 2^k$ ($k \ge 3$), the unit group $(\Z/N\Z)^\times \cong \{\pm 1\} \times \langle 5 \rangle$ has cyclic factor of order $M = N/4$. Writing $a_r \equiv 5^r \pmod N$ ($0 \le r < M$), every odd character satisfies $\chi(-1) = -1$ and $\chi(5) = e^{-2\pi i f / M}$ for a unique frequency $0 \le f < M$. Expressing $L(u, \chi)$ in terms of the Hurwitz zeta function $\zeta(u, x) = \sum_{n=0}^\infty (n + x)^{-u}$ gives, whenever $L(u, \chi) \neq 0$,
\begin{equation}\label{eq:hurwitz_dft}
  \frac{L'}{L}(u, \chi_f) = -\log N + \frac{\sum_{r=0}^{M-1} e^{-2\pi i f r / M}\,\partial_u\bigl[\zeta(u, a_r/N) - \zeta(u, 1 - a_r/N)\bigr]}{\sum_{r=0}^{M-1} e^{-2\pi i f r / M}\,\bigl[\zeta(u, a_r/N) - \zeta(u, 1 - a_r/N)\bigr]},
\end{equation}
which is formally verified in Lean (\texttt{odd\_\hspace{0pt}log\_\hspace{0pt}deriv\_\hspace{0pt}eq\_\hspace{0pt}transform}). Since $\overline{g_\chi(\sigma - it)}$ equals $g_{\bar\chi}(\sigma + it)$, values at negative heights $t_{-j} = -t_j$ are obtained from $t_j$ by conjugation and frequency reversal $f \mapsto (-f) \bmod M$.

For each nonnegative node $s = z_{a, j}$ ($j \ge 0$), we evaluate $u = 1/2 + s$ using $\zeta(u, x) = x^{-u} + \zeta(u, 1 + x)$ for $x \in (0, 1)$, partitioning $(0, 1)$ into $16$ equal bins of width $1/16$ with midpoints $x_\nu = (2\nu + 1)/32$ ($0 \le \nu < 16$). On each bin we expand $\zeta(u, 1 + x)$ in a degree-$20$ Taylor polynomial in $\delta = x - x_\nu$ ($|\delta| \le 1/32$). Because $u \in (1/2 + \alpha_N, 5/8) + i[0, 5]$, every point $v$ in the closed disk $|v - u| \le 1/8$ satisfies $\RePart v > 1/8 > 0$ and $|v| < 6$. For $n \ge 21$, the $n$-th Taylor coefficient satisfies
\[
  \left|\frac{(v)_n}{n!}\,\zeta(v + n, 1 + x_\nu)\right| \le 2\binom{n + 5}{5},
\]
since $|(v)_n|/n! \le \binom{n+5}{5}$ for $|v| < 6$ and $|\zeta(v + n, 1 + x_\nu)| \le 1 + \sum_{m \ge 2} m^{-21} < 2$. With $|\delta| \le 1/32$, consecutive majorants have ratio $< \frac{27}{22} \cdot \frac{1}{32} < \frac{1}{2}$, so the omitted tail for $\zeta(v, 1 + x)$ is bounded in modulus by $4\binom{26}{5}/32^{21} < 6.5 \times 10^{-27}$; Cauchy's integral formula on $|v - u| = 1/8$ multiplies this bound by $8$ for the $u$-derivative. Evaluating the $16$ polynomials and the discrete Fourier transforms~\eqref{eq:hurwitz_dft} in 112-bit FLINT complex ball arithmetic (\texttt{python-flint}~0.9.0~\cite{Johansson2017}) certifies that none of the $M$ denominator balls contains $0$, and produces outward-rounded error radii $< 1.18 \times 10^{-15}$ for every weighted row $g_\chi(z_p)/(1 + z_p)$.

\emph{Step 2: Integer-quantized correlation quadratic form.}
Given $c \in \Z[i]^m$, the correlation term in $c^* A c$ equals the nonnegative character average
\[
  P(c) := \frac{1}{M}\sum_{\chi \in X_N^-} \left|\sum_{p=1}^m \bar c_p\,\frac{g_\chi(z_p)}{1 + z_p}\right|^2
  = \frac{1}{M}\sum_{\chi \in X_N^-} \left|\sum_{p=1}^m c_p\,\overline{\left(\frac{g_\chi(z_p)}{1 + z_p}\right)}\right|^2.
\]
Quantizing the floating-point row midpoints by $2^P$ ($P \le 40$ chosen so all intermediate products fit strictly below $2^{62}$) allows exact accumulation of the quantized square sum $M P_0$ in arbitrary-precision Python integers. If each row has certified ball radius $e_p$, then each character sum has total error bounded by $e = \sum_{p=1}^m (|\RePart c_p| + |\ImPart c_p|)(e_p + 2^{-P})$, and Cauchy--Schwarz gives $|P(c) - P_0| \le 2\sqrt{P_0}\,e + e^2$. Across all witnesses in Table~\ref{tab:cert}, this quantization and row radius contributes less than $9.6 \times 10^{-9}$ to $|c^* A c|/(c^* G c)$.

\emph{Step 3: Accelerated Euler tails for $D_N$ and $K_N$.}
For $w = z_p + \bar z_q$ ($\RePart w \ge 2\alpha_N + \Delta_N/2 > 0$), write $x_p = p^{-w}$ and $a_p = p^{-1-w}$. In $D_N(w)$, subtracting $(\log\zeta)''(2 + 2w) + 2(\log\zeta)''(3 + 3w)$ from $(\log\zeta)''(1 + w)$ cancels the $a_p^2$ and $a_p^3$ terms at odd primes:
\[
  D_N(w) = (\log\zeta)''(1 + w) - (\log\zeta)''(2 + 2w) - 2(\log\zeta)''(3 + 3w)
  - \frac{(\log 2)^2 a_2}{1 - a_2} - \sum_{p \ge 2} (\log p)^2 r(a_p),
\]
where $r(a) = (2a^3 + a^4)/(1 - a^2)^2 - 2a^3/(1 - a^3)^2$ satisfies $|r(a)| \le 8|a|^4$ for $|a| < 1/4$. Summing explicitly over $p \le P_{\mathrm{cut}}$ leaves a tail bounded by $8\sum_{n > P_{\mathrm{cut}}} (\log n)^2 n^{-4} \le 8\bigl((\log P_{\mathrm{cut}})^2 + 2\log P_{\mathrm{cut}} + 2\bigr)/P_{\mathrm{cut}}^3$. Similarly, for $N = 2^k$, the identity (verified in Section~\ref{subsec:dyadic_proof})
\[
  \Sing(N)\Pol_N(w) = \zeta(1 + w)(2 - 2^{-w})\prod_{p > 2} F_p(w),
  \qquad F_p(w) = 1 - \frac{(1 - x_p)^2}{(p - 1)^2},
\]
is accelerated by extracting $\zeta(2 + w)^2/(\zeta(2)\zeta(2 + 2w)) = \prod_p B_p(w)$ with $B_p(w) = 1 - p^2(1 - x_p)^2/(p^2 - x_p)^2$. For $p > P_{\mathrm{cut}} \ge 5$ and $|x_p| \le 1$, $|B_p(w)| \ge 1/2$ and $|F_p(w)/B_p(w) - 1| \le 16/(p - 1)^3$, giving a relative product tail bounded by $\exp(8/(P_{\mathrm{cut}} - 1)^2) - 1$. The constant $C_2$ in $\delta_N$ is enclosed on $[1 - 1/(P_{\mathrm{cut}} - 1),\, 1]$ times the finite product up to $P_{\mathrm{cut}}$.

\emph{Step 4: Witness evaluation and consistency checks.}
On nested subgrids with height strides $4, 2, 1$, the compressed extreme eigenvalues expand monotonically, with finest-grid Gram condition numbers below $28$. Rounding the extreme floating-point generalized eigenvectors at stride $1$ to Gaussian integers and replaying the enclosures at 192-bit precision with $P_{\mathrm{cut}} = 16{,}384$ certifies $c^* G c > 0$ and produces the strict inequalities $\|T_N\|_{\mathrm{lb}} > \delta_{N,\mathrm{ub}}$ in Table~\ref{tab:cert} (achieved by $\lambda_{\max}(T_N)$ for $k = 15, 16$ and by $-\lambda_{\min}(T_N)$ for $k = 17, 18$). By~\eqref{eq:rayleigh} and Lemma~\ref{lem:quat}, $\mathrm{R}(2^k)$ fails for $k = 15, 16, 17, 18$, and at $k = 15, 16$ the ratios $1.19094$ and $1.40940$ also exceed $2/\sqrt{3} \approx 1.15470$, the threshold~\eqref{eq:Snorm} at $\eta_N = 1/4$.
\end{proof}

\begin{remark}[Independent numerical cross-checks]\label{rem:checks}
To guard against implementation or indexing errors in the certification scripts, four independent checks were executed across $k = 15, \dots, 18$: (i)~direct numerical quadrature of the boundary integral $\int_{\Gamma_N} k_z(s)\overline{k_w(s)}\,|ds|$ agreed with $k_z(w)$ to $< 5.4 \times 10^{-15}$; (ii)~accelerated Euler enclosures overlapped direct $2 \times 10^6$-prime enclosures; (iii)~4{,}496 evaluations of induced characters via \texttt{mpmath} and $16$ evaluations of primitive characters via FLINT's native \texttt{dirichlet\_l} fell strictly inside the cached balls (max midpoint discrepancy $< 4.0 \times 10^{-16}$); and (iv)~real-point evaluations $A_{ii}(1 + s)^2$ at $s = 1.25/\log N$ agreed with the independent Euler--Maclaurin code of Section~\ref{sec:dyadic}. Refining the floating-point grid and adding interior layers at $k = 15$ gave $\|T_N\|/\delta_N \in [1.21, 1.25]$, indicating that the certified lower bound $1.191$ is close to the true norm ratio.
\end{remark}

\subsection{Asymptotic failure of Hypothesis R via Maier's matrix method}\label{subsec:maier}
We briefly record how Theorem~\ref{thm:Rcounter} relates to Yilin Liu's asymptotic disproof~\cite{YLiu2026} of Hypothesis $\mathrm{R}$ under $\mathrm{GRH}$, whose proof we checked step by step against~\cite{LiLiu2026}. Polarizing~\cite[Theorem~7.1]{LiLiu2026} at a weight $b$ supported on small integers $m$ and a second weight constantly equal to $1$ near $u = 1$ (so that the continuous model cancels identically, by the same mechanism as Section~\ref{sec:shifted} below) bounds the short-shift prime-pair difference
\[
  B_N(b) = \sum_{(m, N) = 1} \Lambda(m)\,b(m)\bigl[\Lambda(N - m) - \Lambda(N + m)\bigr]
\]
in terms of $\sqrt{N}\|T_N\|$ times the $L^2$-scale norm of $b$. Averaging $N$ over an arithmetic progression $N \equiv a \pmod Q$ with $Q = \prod_{p \le z} p$ as in Maier's matrix method~\cite{Maier1985}, the sifted densities of $N - m$ and $N + m$ are governed by Buchstab's function $\omega(u)$ and $\omega(u + 1)$ at suitable logarithmic ratios $u$, and choosing $u$ with $\omega(u) > \omega(u + 1)$ produces $\ge X\exp(-(\log X)^\varepsilon)$ even moduli $N \in [X, 2X]$ with $\sqrt{N}\|T_N\| > (\log N)^D$ for any fixed $D > 0$. Because $u$, $a$, and $N$ are selected nonconstructively by averaging, that argument yields no explicit $N$, whereas Theorem~\ref{thm:Rcounter} exhibits concrete failures at $N = 2^{15}, \dots, 2^{18}$.

\section{Shifted Prime Pairs from Hypothesis S}\label{sec:shifted}

We now prove Theorem~\ref{thm:shifted} by polarizing the quadratic-form identity of~\cite[Section~7]{LiLiu2026}.

\begin{proof}[Proof of Theorem~\ref{thm:shifted}]
Fix a nonzero real function $f \in C_c^\infty((1/4, 1/3))$ and set $g(u) = f(u - 1) \in C_c^\infty((5/4, 4/3))$. Define $\Phi_1(u) = u^{1/2}f(u)$ and $\Phi_2(u) = u^{1/2}g(u)$, with Mellin transforms $\widetilde{\Phi}_r(s) = \int_0^\infty \Phi_r(u) u^{s-1}\,du$ ($r = 1, 2$). For even $N > e^{10}$ satisfying $\mathrm{GRH}(N)$ and $\sigma = 1/9 \in S_N$, consider the bounded linear functionals on $H_N$ defined as in~\cite[Section~7.2]{LiLiu2026} by
\[
  \ell_{N, r}(h) = \frac{1}{2\pi i}\int_{(\sigma)} N^s \widetilde{\Phi}_r(s)(1 + s)\,h(s)\,ds, \qquad r \in \{1, 2\},
\]
and let $v_{N, r} \in H_N$ be their Riesz vectors, $\ell_{N, r}(h) = \langle h, v_{N, r} \rangle_{H_N}$. Setting $V_r(u) = \Phi_r(u) - u\Phi_r'(u)$, the exact norm formula~\cite[Proposition~7.4, (7.15)]{LiLiu2026} gives
\[
  \|v_{N, r}\|_{H_N}^2 = \frac{1}{2\pi}\int_0^\infty \frac{(Nu)^{2\alpha_N}|V_r(u)|^2}{1 + (Nu)^{-2\Delta_N}}\,\frac{du}{u}.
\]
On $\operatorname{supp} V_r \subset (0, 4/3]$, since $\alpha_N = 1/\log N$ we have $(Nu)^{2\alpha_N} = e^2 u^{2/\log N} \le e^2(4/3)^{2/\log N} \ll 1$, while $1 + (Nu)^{-2\Delta_N} \ge 1$. Hence $\|v_{N, r}\|_{H_N} \ll_f 1$ for $r = 1, 2$.

Repeating the Bochner-integral calculation of~\cite[Theorem~7.1]{LiLiu2026} for $\langle T_N v_{N, 1}, v_{N, 2} \rangle_{H_N}$ (using real-valuedness of $\Phi_1, \Phi_2$, so that $\widetilde{\Phi}_2(\sigma - iy)$ is the complex conjugate of $\widetilde{\Phi}_2(\sigma + iy)$) yields the exact bilinear identity
\begin{equation}\label{eq:polarized_id}
  \langle T_N v_{N, 1}, v_{N, 2} \rangle_{H_N}
  = \frac{1}{(2\pi i)^2}\int_{(\sigma)}\int_{(\sigma)} N^{s+z}\widetilde{\Phi}_1(s)\widetilde{\Phi}_2(z)\,E_N(s, z)\,ds\,dz.
\end{equation}
We evaluate the three components $P_N$, $D_N$, and $K_N$ of~\eqref{eq:polarized_id} in turn.

First, rapid vertical decay of $\widetilde{\Phi}_1, \widetilde{\Phi}_2$ and polynomial vertical growth of $g_\chi$ under $\mathrm{GRH}(N)$~\cite[Lemma~3.4]{LiLiu2026} allow shifting both contours in the $P_N$ and $D_N$ integrals to $\RePart s = \RePart z = 3/4 > 1/2$, where the Dirichlet series converge absolutely. Termwise Mellin inversion and odd-character orthogonality~\cite[(2.1)]{LiLiu2026} give
\begin{align*}
  I_P - I_D &= \frac{1}{N}\sum_{\substack{n, m \ge 1 \\ (nm, N) = 1}} \Lambda(n)\Lambda(m)\,f\!\left(\frac{n}{N}\right)g\!\left(\frac{m}{N}\right)
  \bigl(\mathbf{1}_{n \equiv m \bmod N} - \mathbf{1}_{n \equiv -m \bmod N}\bigr) \\
  &\quad - \frac{1}{N}\sum_{(n, N) = 1} \Lambda(n)^2\,f\!\left(\frac{n}{N}\right)g\!\left(\frac{n}{N}\right).
\end{align*}
Since $\operatorname{supp} f \subset (1/4, 1/3)$ and $\operatorname{supp} g \subset (5/4, 4/3)$, the diagonal product $f(n/N)g(n/N)$ vanishes identically. Moreover, whenever $f(n/N)g(m/N) \neq 0$, we have
\[
  \frac{m - n}{N} \in \left(\frac{11}{12},\, \frac{13}{12}\right), \qquad
  \frac{m + n}{N} \in \left(\frac{3}{2},\, \frac{5}{3}\right).
\]
Thus $N \nmid (m + n)$, while $m \equiv n \pmod N$ holds if and only if $m = n + N$, in which case $g(m/N) = f(n/N)$ and $(m, N) = (n, N)$. Consequently,
\[
  I_P - I_D = \frac{1}{N}\sum_{(n, N) = 1} \Lambda(n)\Lambda(n + N)\,f\!\left(\frac{n}{N}\right)^2.
\]

Second, for the model integral $I_K$, using $K_N(s, z) = N^{-s-z} S_N(s + z) K_-(s, z)$ on $\RePart s = \RePart z = \sigma = 1/9$ as in~\cite[Lemma~7.2]{LiLiu2026}, Euler's Beta integrals transform the $(s, z)$ integral at fixed $w = s + z$ into $\frac{1}{2\pi i}\int_{(2\sigma)} S_N(w)\widetilde{J}_{f, g}(w)\,dw$, where for $y > 0$,
\[
  J_{f, g}(y) = \int_0^\infty \bigl[f(u)g(u + y) + g(u)f(u + y)\bigr]\,du - \int_0^y f(u)g(y - u)\,du.
\]
Integrating $J_{f, g}(y)$ over $y \in (0, \infty)$ by Tonelli's theorem, the first two terms partition $\{u > 0, v > 0, u \neq v\}$ into $v > u$ and $u > v$, contributing $\bigl(\int_0^\infty f\bigr)\bigl(\int_0^\infty g\bigr)$, which cancels the convolution integral $\int_0^\infty \int_0^y f(u)g(y - u)\,du\,dy$. Thus $\widetilde{J}_{f, g}(1) = \int_0^\infty J_{f, g}(y)\,dy = 0$, removing the simple pole of $S_N(w) = \Sing(N)\zeta(w)\Pol_N(w)$ at $w = 1$. Shifting the $w$-contour to $\RePart w = 3/2$ and inverting termwise yields $I_K = \sum_{k=1}^\infty \Sing(kN) J_{f, g}(k)$. For integer $k \ge 1$: $f(u + k) = 0$ for $u > 0$ since $u + k > 1/3$; $f(u)g(k - u) = 0$ since $u + (k - u) = k \notin (3/2, 5/3)$; and $f(u)g(u + k) = f(u)f(u + k - 1)$ vanishes for $k \ge 2$ and equals $f(u)^2$ for $k = 1$. Hence $I_K = \Sing(N)\int_0^\infty f(u)^2\,du$.

Combining $E_N = P_N - D_N - K_N$ with Cauchy--Schwarz and~\eqref{eq:Snorm} under Hypothesis $\mathrm{S}$ gives
\[
  \begin{aligned}
    \left|\frac{1}{N}\sum_{(n, N) = 1} \Lambda(n)\Lambda(n + N)\,f\!\left(\frac{n}{N}\right)^2 - \Sing(N)\int_0^\infty f(u)^2\,du\right|
    &\le \|T_N\|\,\|v_{N, 1}\|_{H_N}\|v_{N, 2}\|_{H_N} \\
    &\ll_f \frac{\Sing(N)}{h(N)},
  \end{aligned}
\]
proving~\eqref{eq:shifted}. Proper prime powers $p^r$ ($r \ge 2$) in either $n$ or $n + N$ up to $2N$ contribute $O((\log N)^2/\sqrt{N})$ after dividing by $N$, leaving $\gg_f \Sing(N)N/(\log N)^2$ prime pairs.
\end{proof}

\begin{remark}[Multiples $jN$ and lack of residue-class averaging]\label{rem:jN}
For any fixed integer $j \ge 1$, taking $g(u) = f(u - j)$ in the same argument isolates the $k = j$ term of $\sum_{k \ge 1}\Sing(kN)J_{f, g}(k)$ and yields
\[
  \frac{1}{N}\sum_{(n, N) = 1}\Lambda(n)\Lambda(n + jN)\,f\!\left(\frac{n}{N}\right)^2
  = \Sing(jN)\int_0^\infty f(u)^2\,du + O_{f, j}\!\left(\frac{\Sing(N)}{h(N)}\right),
\]
while for $j \ge 2$ taking $g(u) = f(j - u)$ similarly yields the Goldbach-type asymptotic for $n + m = jN$ with $(nm, N) = 1$ and $n \in (N/4, N/3)$, again with main term $\Sing(jN)\int_0^\infty f(u)^2\,du$ ($j = 1$ being the Goldbach weight itself). Conceptually, odd-character orthogonality modulo $N$ only ties the two variables through $n \equiv \pm m \pmod N$; once smooth weights fix both variables at scale $O(N)$, each congruence class contains at most a single line $m - n = jN$ or $n + m = jN$ in the support, so no averaging across distinct shifts or moduli remains available.
\end{remark}

\section{Dyadic Second Moment and Numerical Tests of Hypothesis S}\label{sec:dyadic}

\subsection{Proof of Proposition~\ref{prop:dyadic}}\label{subsec:dyadic_proof}

\begin{proof}[Proof of Proposition~\ref{prop:dyadic}]
Let $N = 2^k$, $L = \log N$, and fix $c > 1$. For sufficiently large $k$, $s = c/L$ lies in $S_N = (1/L, 1/8)$ at distance $d_N(s) = \min(c - 1, L/8 - c)/L = (c - 1)/L$ from $\Gamma_N$. By~\cite[(5.8)]{LiLiu2026},
\[
  |E_N(s, s)| \le \frac{(1 + s)^2}{8 d_N(s)}\,\|T_N\| = \frac{(1 + c/L)^2}{8(c - 1)}\,L\,\|T_N\|.
\]
Along $N = 2^k$, $\Sing(N) = 2C_2$ is constant, so Hypothesis $\mathrm{S}$ implies $\|T_N\| = o(1)$ and hence $E_N(s, s) = o(L)$.

Write $w = 2s = 2c/L \to 0^+$. First, $D_N(w) = \sum_{n\text{ odd}} \Lambda(n)^2 n^{-1-w}$ is independent of $k$ and differs from $(\log\zeta)''(1 + w) = w^{-2} + O(1)$ by an analytic Dirichlet series near $w = 0$, so $D_N(w) = w^{-2} + O(1) = L^2/(4c^2) + O(1)$. Second, factoring $\Pol_N(w) = \zeta(1 + w) R_N(w)$ for $N = 2^k$ gives
\[
  \Sing(2^k) R_{2^k}(w) = (2 - 2^{-w}) \prod_{p > 2}\left(1 - \left(\frac{1 - p^{-w}}{p - 1}\right)^2\right),
\]
using $(p(p - 2) + 2p^{-w} - p^{-2w})/(p - 1)^2 = 1 - ((1 - p^{-w})/(p - 1))^2$ (\texttt{dyadic\_local\_factor}). For each $p \ge 3$ and $w \ge 0$, $0 \le (1 - p^{-w})/(p - 1) \le w\log p / (p - 1)$, and induction over finite sets combined with passage to the limit (\texttt{dyadic\_infinite\_product\_bound}) gives
\[
  0 \le 1 - \prod_{p > 2}\left(1 - \left(\frac{1 - p^{-w}}{p - 1}\right)^2\right) \le w^2 \sum_{n=2}^\infty \left(\frac{\log n}{n - 1}\right)^2 = O(w^2).
\]
Since $2 - 2^{-w} = 1 + w\log 2 + O(w^2)$, we obtain $\Sing(2^k)R_{2^k}(w) = 1 + w\log 2 + O(w^2)$. Third, in~\eqref{eq:KN}, Euler's constant cancels in $\zeta(1 + w)\zeta(1 - w) = (w^{-1} + \gamma + O(w))(-w^{-1} + \gamma + O(w)) = -w^{-2} + O(1)$, while differentiating $\pi^w X_1(w/2)^2 = \pi^w [\Gamma(3/4 - w/4)/\Gamma(3/4 + w/4)]^2$ at $w = 0$ gives $1 + w[\log\pi - \psi_0(3/4)] + O(w^2)$ (\texttt{odd\_gamma\_factor\_deriv}). Since $N^{-w} = e^{-2c}$ is exact, multiplying these expansions yields
\[
  K_N(s, s) = -\frac{e^{-2c}}{4c^2}\,L^2 - \frac{e^{-2c}\bigl(\log(2\pi) - \psi_0(3/4)\bigr)}{2c}\,L + O(1).
\]
Adding $D_N(w)$ and $E_N(s, s) = o(L)$ gives~\eqref{eq:dyadic_asymp}. At $c = 2$, the leading coefficient $(1 - e^{-4})/16$ agrees with the Goldston--Gonek--Montgomery coefficient~\cite{GGM2001} at $a = 2$.

For the Conrey--Farmer--Zirnbauer comparison~\cite[\S 5.1]{CFZ2008}, raising the modulus from $2^j$ to $2^k$ ($2 \le j \le k$) adds no prime divisors and leaves every nonprincipal Dirichlet $L$-function unchanged (\texttt{same\_prime\_divisors\_LFunction}). Applying $\partial_\alpha \partial_\beta|_{\alpha=\beta=\gamma=\delta=s}$ to the unitary ratios recipe for $L(1/2 + \alpha, \chi)L(1/2 + \beta, \bar\chi)/[L(1/2 + \gamma, \chi)L(1/2 + \delta, \bar\chi)]$ over primitive odd characters of conductor $q = 2^j$, the zero-swap term gives $D_N(w)$, while in the double-swap term (root-number product $1$) extracting the $2$-adic zeta ratio $Z(1 - \alpha - \beta)Z(1 + \gamma + \delta)/[Z(1 - \beta + \delta)Z(1 - \alpha + \gamma)]$ ($Z(t) = (1 - 2^{-t})\zeta(t)$, residue $1/2$ at $t = 1$) leaves at each odd prime the local factor $((1 - p^{-1-w})(1 - 2/p + p^{-1-w}))/(1 - 1/p)^2 = 1 - ((1 - p^{-w})/(p - 1))^2$ (\texttt{ratios\_odd\_prime\_factor}), identical to $R_{2^k}(w)$, together with $(N/q)^w(2 - 2^w)K_N(s, s)$. Modulo $2^k$ ($k \ge 3$), there are $2^{j-3}$ primitive odd characters of conductor $2^j$ for $3 \le j \le k$ and $1$ of conductor $4$, out of $2^{k-2}$ total. Averaging $(N/q)^w$ with $m = k - 2$ and $v = 2^w$ gives (\texttt{finite\_conductor\_average})
\[
  (2 - v)\left(\frac{1}{2}\sum_{d=0}^{m-1}\left(\frac{v}{2}\right)^d + \left(\frac{v}{2}\right)^m\right)
  = 1 + (1 - v)\left(\frac{v}{2}\right)^m.
\]
Hence the full-family ratios expression equals $D_N(w) + K_N(s, s) + K_N(s, s)(1 - 2^w)2^{(w-1)(k-2)}$. For $w = 2c/L$, $K_N(s, s) = O_c(L^2)$, $1 - 2^w = O_c(L^{-1})$, and $2^{(w-1)(k-2)} = O_c(N^{-1})$, so the discrepancy between the two models is $O_c(L/N)$.
\end{proof}

\subsection{Numerical evaluation up to \texorpdfstring{$N = 2^{28}$}{N = 2\textasciicircum 28}}\label{subsec:dyadic_num}
Using sixth-order Euler--Maclaurin summation for $\zeta(1/2 + s, a)$ and $\partial_s\zeta(1/2 + s, a)$ coupled with real-input FFTs over conjugate character pairs (validated to $3.6 \times 10^{-15}$ against 45-digit \texttt{mpmath} at $N = 32$, and cross-checked between adjacent levels $k - 1$ and $k$ via $g_{k, 2r} = g_{k-1, r}$ to $< 5.4 \times 10^{-12}$), we evaluated $A_{2^k}(c/L)$ up to $k = 28$ ($N = 268{,}435{,}456$). Table~\ref{tab:dyadic} lists every computed level at which $c/L$ lies in $S_N$: for $c = 1.25$ this holds from $k = 15$, and for $c = 2$ from $k = 24$. In all cases $|E_N|/L$ is small and decreases overall, with primitive and induced subfamilies individually matching their conductor-weighted models $D_N + (2 - 2^w)K_N$ and $D_N + 2^w K_N$. These computations reveal no conflict with Hypothesis $\mathrm{S}$.

\begin{table}[htbp]
\centering
\caption{Odd-character second moment $A_N(c/\log N)$ versus $D_N + K_N$ for $N = 2^k$ ($L = k\log 2$), decomposed into primitive ($q = 2^k$) and inherited ($q \le 2^{k-1}$) normalized residuals.}\label{tab:dyadic}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$c$ & $k$ & $A_N(c/L)$ & $D_N + K_N$ & $E_N / L$ & Primitive / Inherited $\mathrm{res}/L$ \\
\midrule
$1.25$ & $15$ & $13.520189826$ & $13.528404577$ & $-7.90 \times 10^{-4}$ & $-1.06 \times 10^{-2}$ / $+9.00 \times 10^{-3}$ \\
$1.25$ & $16$ & $15.561466904$ & $15.615675817$ & $-4.89 \times 10^{-3}$ & $-8.64 \times 10^{-3}$ / $-1.13 \times 10^{-3}$ \\
$1.25$ & $17$ & $17.831161501$ & $17.846284971$ & $-1.28 \times 10^{-3}$ & $+2.40 \times 10^{-3}$ / $-4.97 \times 10^{-3}$ \\
$1.25$ & $18$ & $20.251146658$ & $20.220043869$ & $+2.49 \times 10^{-3}$ & $+6.05 \times 10^{-3}$ / $-1.07 \times 10^{-3}$ \\
$1.25$ & $21$ & $28.208757584$ & $28.198570117$ & $+7.00 \times 10^{-4}$ & $+3.75 \times 10^{-3}$ / $-2.35 \times 10^{-3}$ \\
$1.25$ & $24$ & $37.458509192$ & $37.460115323$ & $-9.66 \times 10^{-5}$ & $-9.81 \times 10^{-4}$ / $+7.88 \times 10^{-4}$ \\
$1.25$ & $25$ & $40.830368353$ & $40.831894608$ & $-8.81 \times 10^{-5}$ & $-7.35 \times 10^{-5}$ / $-1.03 \times 10^{-4}$ \\
$1.25$ & $26$ & $44.341510784$ & $44.345822518$ & $-2.39 \times 10^{-4}$ & $-3.71 \times 10^{-4}$ / $-1.07 \times 10^{-4}$ \\
$1.25$ & $27$ & $48.001311793$ & $48.001821760$ & $-2.73 \times 10^{-5}$ & $+2.20 \times 10^{-4}$ / $-2.75 \times 10^{-4}$ \\
$1.25$ & $28$ & $51.799450637$ & $51.799822310$ & $-1.92 \times 10^{-5}$ & $+3.65 \times 10^{-6}$ / $-4.20 \times 10^{-5}$ \\
\midrule
$2.00$ & $24$ & $15.611425598$ & $15.611843830$ & $-2.51 \times 10^{-5}$ & $-1.40 \times 10^{-4}$ / $+9.01 \times 10^{-5}$ \\
$2.00$ & $25$ & $17.024431323$ & $17.024269649$ & $+9.33 \times 10^{-6}$ & $+4.63 \times 10^{-5}$ / $-2.77 \times 10^{-5}$ \\
$2.00$ & $26$ & $18.496733956$ & $18.496668023$ & $+3.66 \times 10^{-6}$ & $-1.70 \times 10^{-7}$ / $+7.48 \times 10^{-6}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Unitary Cumulative-Kernel Reduction and Sieve Bounds}\label{sec:reduction}

\subsection{Proof of Theorem~\ref{thm:reduction}(a)--(b): Fourier--Laplace unitary representation}\label{subsec:unitary}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}(a)--(b)]
Write $\alpha = \alpha_N = 1/L$ and $\beta = 1/8$. By~\cite[Lemma~5.2]{LiLiu2026}, the Fourier--Laplace map $(U_H \psi)(s) = (2\pi)^{-1/2}\int_\R \psi(\tau)e^{s\tau}\,d\tau$ is unitary from $L^2(\R, w_{H, N}(\tau)\,d\tau)$ onto $H_N$, where $w_{H, N}(\tau) = e^{2\alpha\tau} + e^{2\beta\tau}$. Under the change of variables $X = e^{-\tau}$ ($d\tau = -dX/X$) and $\xi(X) = \sqrt{X^{-2\alpha} + X^{-2\beta}}\,\psi(-\log X)$, $H_N$ is unitarily isomorphic to $L^2((0, \infty), dX/X)$.

We identify the Fourier--Laplace density of $(s, z) \mapsto E_N(s, z)/((1 + s)(1 + z))$ on $S_N \times S_N$. First, for $\RePart s > 1/2$, writing $S_\chi(X) = \sum_{n \le X} \Lambda(n)\chi(n)\sqrt{n}$ and integrating by parts gives
\[
  \frac{g_\chi(s)}{1 + s} = -\int_1^\infty X^{-1 - s} S_\chi(X)\,\frac{dX}{X}.
\]
Under $\mathrm{GRH}(N)$, $g_\chi(s)/(1 + s)$ is holomorphic on $\RePart s > 0$ and uniformly square-integrable on vertical lines in $[\alpha, 3/4]$~\cite[Lemma~3.4]{LiLiu2026}, so~\cite[Lemma~5.2]{LiLiu2026} preserves this Fourier--Laplace density down to $S_N$. Averaging over $\chi \in X_N^-$ and subtracting the rank-one diagonal vectors $n^{-s}/(1 + s) = \int_n^\infty X^{-1 - s} n\,dX/X$ removes the $n = m$ terms (\texttt{odd\_\allowbreak rectangle\_\allowbreak projection\_\allowbreak sub\_\allowbreak diagonal}), yielding on $S_N \times S_N$ (in the $L^2$ sense on vertical lines)
\begin{equation}\label{eq:PD_mellin}
  \frac{P_N(s, z) - D_N(s + z)}{(1 + s)(1 + z)}
  = \int_0^\infty \int_0^\infty X^{-1 - s} Y^{-1 - z} C_N(X, Y)\,\frac{dX}{X}\frac{dY}{Y}.
\end{equation}

Second, for $M_N(X, Y) = \sum_{j \ge 1}\Sing(jN) J_{jN}(X, Y)$ in~\eqref{eq:MN}--\eqref{eq:Jh}, note that $J_h(X, Y) = 0$ for $h > X + Y$ and $\int_0^\infty J_h(X, Y)\,dh = 0$ (the two difference regions $u > v$ and $v > u$ together cover $(0, X] \times (0, Y]$ once, matching the sum region). Set $c_N = N/\varphi(N)$ and $H_N(h) = \sum_{jN \le h} \Sing(jN) - c_N h/N$. Writing $\Sing(jN)/\Sing(N) = \sum_{d \mid j} b_N(d)$ with $b_N$ supported on odd squarefree integers coprime to $N$ and $b_N(p) = 1/(p - 2)$, Mertens' theorem gives $\sum_{d \le J} b_N(d) \ll \log(2 + J)$, whence
\begin{equation}\label{eq:HN_bound}
  |H_N(h)| \ll \Sing(N)\log(2 + h/N) \quad (h \ge 0), \qquad
  H_N(h) = -c_N \frac{h}{N} \quad (0 \le h < N).
\end{equation}
For $X \ge Y$, each of the three integrands in $J_h(X, Y)$ at fixed $v \in [0, Y]$ is monotone on its support in $h$ of height $\le \sqrt{Xv}$, so $\Var_h J_h(X, Y) \ll Y\sqrt{XY}$ and $h \mapsto J_h(X, Y)$ is absolutely continuous. Integrating by parts against $\int_0^\infty J_h\,dh = 0$ gives
\begin{equation}\label{eq:MN_ibp}
  \begin{aligned}
    M_N(X, Y) &= -\int_0^\infty H_N(h)\,\partial_h J_h(X, Y)\,dh, \\
    \frac{|M_N(X, Y)|}{XY} &\ll \Sing(N)\sqrt{\frac{\min(X, Y)}{\max(X, Y)}}\log\!\left(2 + \frac{X + Y}{N}\right).
  \end{aligned}
\end{equation}
For $0 < \RePart s, \RePart z < 1/4$ (which contains $S_N \times S_N$, where $2\alpha < \RePart(s + z) < 1/4 < 1$),~\eqref{eq:HN_bound} and~\eqref{eq:MN_ibp} justify Fubini's theorem. Since $\iint X^{-1-s}Y^{-1-z} J_h(X, Y)\,\frac{dX}{X}\frac{dY}{Y} = h^{-s-z} K_-(s, z)/((1 + s)(1 + z))$ by~\cite[Lemma~4.1]{LiLiu2026}, integrating by parts in $h$ identifies the double Mellin transform of $M_N(X, Y)$ with
\[
  \left[(s + z)\int_0^\infty H_N(h) h^{-s-z-1}\,dh\right] \frac{K_-(s, z)}{(1 + s)(1 + z)}
  = \frac{N^{-s-z} S_N(s + z) K_-(s, z)}{(1 + s)(1 + z)} = \frac{K_N(s, z)}{(1 + s)(1 + z)},
\]
because on $\RePart w > 1$ one has
\[
  N^{-w}S_N(w) = w\int_N^\infty \bigl(H_N(h) + c_N h/N\bigr)h^{-w-1}\,dh
  = w\int_N^\infty H_N(h)h^{-w-1}\,dh + \frac{w c_N}{w - 1}N^{-w},
\]
and on $0 < \RePart w < 1$ the last term equals $w\int_0^N (-c_N h/N)h^{-w-1}\,dh = w\int_0^N H_N(h)h^{-w-1}\,dh$.

Subtracting $M_N$ from~\eqref{eq:PD_mellin} and setting $X = e^{-\tau}$, $Y = e^{-\upsilon}$ gives on $S_N \times S_N$ the real symmetric Fourier--Laplace density $\Theta(\tau, \upsilon) = 2\pi e^{\tau + \upsilon}[C_N(e^{-\tau}, e^{-\upsilon}) - M_N(e^{-\tau}, e^{-\upsilon})]$. For $h = U_H\psi \in H_N$, Plancherel along the two boundary lines $z = x + it$ ($x \in \{\alpha, \beta\}$) yields
\[
  \sum_{x \in \{\alpha, \beta\}} \int_\R e^{(x - it)\upsilon} h(x + it)\,dt
  = \sqrt{2\pi}\,(e^{2\alpha\upsilon} + e^{2\beta\upsilon})\psi(\upsilon)
  = \sqrt{2\pi}\,w_{H, N}(\upsilon)\psi(\upsilon).
\]
Substituting this into~\eqref{eq:TN} gives $(T_N(U_H\psi))(s) = (U_H\tilde\psi)(s)$, where
\[
  \tilde\psi(\tau) = \int_\R \Theta(\tau, \upsilon)\psi(\upsilon)w_{H, N}(\upsilon)\,d\upsilon.
\]
Passing to the orthonormalized density $\xi(X) = \sqrt{X^{-2\alpha} + X^{-2\beta}}\,\psi(-\log X)$ in $L^2((0, \infty), dX/X)$ multiplies the kernel $\Theta(-\log X, -\log Y)$ by
\[
  \sqrt{X^{-2\alpha} + X^{-2\beta}}\sqrt{Y^{-2\alpha} + Y^{-2\beta}}
  = (XY)^{-\alpha}\sqrt{1 + X^{-2\Delta_N}}\sqrt{1 + Y^{-2\Delta_N}},
\]
proving~\eqref{eq:KN_unitary}.

Since $\mu_N(X) := \sqrt{1 + X^{-2\Delta_N}} \ge 1$ for every $X > 0$, multiplication by $\mu_N(X)^{-1}$ is a contraction on $L^2((0, \infty), dX/X)$, which gives the exact lower bound $\|\CumB_\alpha\| \le \|\ResK_N\| = \|T_N\|$ with no error term (note that by Plancherel along $\RePart s = \alpha$, $\CumB_\alpha$ is unitarily equivalent to the left-boundary compression $T_{\alpha\alpha}$ of $\widetilde{T}_N$). On $\{X \ge 1,\, Y \ge 1\}$ we have $\mu_N(X) \le \sqrt{2}$, so $\|\mathbf{1}_{X, Y \ge 1}\ResK_N\| \le 2\|\mathbf{1}_{X, Y \ge 1}\CumB_\alpha\|$. On $\{\min(X, Y) < 1\}$, $C_N(X, Y) = 0$ and $M_N(X, Y) = 0$ unless $\max(X, Y) > N - 1$; for $0 < X < 1$ and $Y > N - 1$, we have $\mu_N(X)X^{-\alpha} \le \sqrt{2}\,X^{-\beta}$ and $\mu_N(Y)Y^{-\alpha} \le \sqrt{2}\,Y^{-\alpha}$, so~\eqref{eq:MN_ibp} bounds
\[
  |\ResK_N(X, Y)| \ll \Sing(N) X^{1/2 - \beta} Y^{-1/2 - \alpha}\log(2 + Y/N) = \Sing(N) X^{3/8} Y^{-1/2 - \alpha}\log(2 + Y/N),
\]
whose $L^2(dX/X\,dY/Y)$ norm on $\{0 < X < 1,\, Y > N - 1\}$ (and symmetrically on $\{0 < Y < 1,\, X > N - 1\}$) is $O(\Sing(N)N^{-1/2})$. The same bound holds without $\mu_N$ for $\CumB_\alpha$. This proves~\eqref{eq:norm_sandwich} and completes~(a).

For~(b), both $C_N$ and $M_N$ vanish when $X + Y < N$. On $\{X, Y \ge 1,\, X + Y \ge N,\, XY < N^2/L^7\}$ with $X \ge Y$ (so $X \ge N/2$), for each $m \le Y$ the congruence $n \equiv \pm m \pmod N$ has $O(X/N)$ solutions $n \le X$, giving $|C_N(X, Y)|/(XY) \ll \sqrt{XY} L^2/N$, while $|M_N(X, Y)|/(XY) \ll \Sing(N)\sqrt{XY}/N$. Integrating $(XY)^{1 - 2\alpha}(L^4/N^2)$ over $\log X + \log Y \le 2L - 7\log L$ yields a Hilbert--Schmidt norm $O(L^{-1})$. Finally, at $\gamma = \alpha/2$,~\cite[Proposition~6.5]{LiLiu2026} gives $\|\CumB_\gamma\|_{\mathrm{HS}} \ll L^2 + \gamma^{-2} \ll L^2$. On $\{X, Y \ge 1,\, XY > N^{6\log L}\}$ we have $\CumB_\alpha(X, Y) = (XY)^{-\alpha/2}\CumB_\gamma(X, Y)$ with $(XY)^{-\alpha/2} < e^{-3\log L} = L^{-3}$, contributing $O(L^{-1})$ in Hilbert--Schmidt norm. Finally, if $\|T_N\|/\Sing(N) \le u_N \to 0$, choosing $h(N) = \min\bigl(1/(2u_N), \sqrt{N\Sing(N)}/(2L^{3/2})\bigr) \to \infty$ gives $\eta_N \le 1/4$ and satisfies~\eqref{eq:Snorm}; conversely,~\eqref{eq:Snorm} with $\eta_N \le 1/4$ implies $\|T_N\|/\Sing(N) \le (\sqrt{3}\,h(N))^{-1} \to 0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:reduction}(c): Selberg upper bounds and Schur's test}\label{subsec:sieve}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}(c)]
We establish the pointwise majorant
\[
  \frac{|C_N(X, Y) - M_N(X, Y)|}{XY} \ll \Sing(N)\frac{\sqrt{XY}}{N}
\]
outside the small corner where $\min(X, Y) < N^{1/4}$ and $\max(X, Y) < N^{5/4}$. For $M_N$, summing $|J_{jN}(X, Y)| \ll \min(X, Y)\sqrt{XY}$ over $j \le (X + Y)/N$ using $\sum_{j \le J}\Sing(jN) \ll \Sing(N)J$ already gives $|M_N(X, Y)|/(XY) \ll \Sing(N)\sqrt{XY}/N$ whenever $X + Y \ge N$.

\emph{Case 1: $N^{1/4} \le X, Y \le N^{5/4}$ ($X + Y \ge N$).}
Set $W = \min(X, Y) \ge N^{1/4}$ and $z = W^{1/8}$. Each line $n \pm m = h$ ($h = jN$ even) meets $(0, X] \times (0, Y]$ in an interval of length $\ell \le W$. Sieving $n(n \pm h)$ by squarefree $d \le z$ with local exclusion count $\rho_h(p) = 1$ ($p \mid h$) and $\rho_h(p) = 2$ ($p \nmid h$), Selberg's quadratic weights $\lambda_d$ ($|\lambda_d| \le 1$, $\lambda_1 = 1$) bound pairs of primes $> z$ by $\ell / G(z) + O(z^4)$, where $G(z) = \sum_{d \le z}\mu(d)^2 \prod_{p \mid d} \rho_h(p)/(p - \rho_h(p))$. Normalizing $g(d) = \prod_{p \mid d}\rho_h(p)/(p - \rho_h(p))$ on $\{p \mid d \implies p \le z^\theta\}$ into a probability measure, the expected value of $\log d$ is $\le 2\sum_{p \le z^\theta} (\log p)/p \le \frac{1}{2}\log z$ for a small absolute $\theta > 0$, so Markov's inequality and Mertens' product give $G(z) \gg (\log z)^2/\Sing(h)$. Primes $\le z$ add $O(z)$ pairs, and higher prime powers $p^r \le 2N^{5/4}$ ($r \ge 2$) add $O(\sqrt{W}\log N)$ pairs. Multiplying by $\Lambda(n)\Lambda(m) \ll L^2$ and $\sqrt{nm} \le \sqrt{XY}$, each family contributes $\ll \Sing(h)W\sqrt{XY}$, and summing over $j \le (X + Y)/N$ gives $|C_N(X, Y)|/(XY) \ll \Sing(N)\sqrt{XY}/N$.

\emph{Case 2: $\max(X, Y) \ge N^{5/4}$.}
By symmetry assume $X \ge Y$ and $X \ge N^{5/4}$. We first show uniformly for $(a, N) = 1$ that
\begin{equation}\label{eq:BT_like}
  \sum_{\substack{n \le X \\ n \equiv a \bmod N}} \Lambda(n) \ll \frac{X}{\varphi(N)}.
\end{equation}
Writing $n = a + kN$ ($0 \le k \le T := X/N$, $T \ge N^{1/4}$), Selberg's upper-bound sieve on $k$ modulo primes $p \nmid N$ up to $z = T^{1/8}$ gives $\ll \frac{TN}{\varphi(N)\log z} + z^4 + z \ll \frac{X}{\varphi(N)\log X}$ primes, contributing $\ll X/\varphi(N)$ after weighting by $\log X$. For prime powers $p^r \equiv a \pmod N$ with $2 \le r \le 7$, the $r$-th power map on $(\Z/N\Z)^\times$ has kernel size $\le r^{\omega(N)+1} \ll_r N^{1/16}$, giving $\ll_r N^{1/16}(X^{1/r}/N + 1)\log X = o(X/N)$ since $X \ge N^{5/4}$, while all $r \ge 8$ contribute $O(X^{1/8}(\log X)^2) = o(X/N)$, proving~\eqref{eq:BT_like}.

Fixing $m \le Y$ with $(m, N) = 1$, both nonnegative sums of $\Lambda(n)\sqrt{n}$ over $n \le X$ with $n \equiv \pm m \pmod N$ are bounded by $M \ll X^{3/2}/\varphi(N)$, so after deleting $n = m$ their signed difference still has modulus $\le M$ (\texttt{abs\_\hspace{0pt}signed\_\hspace{0pt}rectangle\_\hspace{0pt}le\_\hspace{0pt}of\_\hspace{0pt}progression\_\hspace{0pt}bounds}). Summing against $\sum_{m \le Y} \Lambda(m)\sqrt{m} \ll \allowbreak Y^{3/2}$ and using $N/\varphi(N) \ll \Sing(N)$ again yields $|C_N(X, Y)|/(XY) \ll \Sing(N)\sqrt{XY}/N$.

\emph{Completion via Schur's test.}
On the remaining corner $\{1 \le \min(X, Y) < N^{1/4},\, N/2 \le \max(X, Y) < N^{5/4}\}$, we have $XY < N^{3/2}$; the trivial progression bound $O(X/N + 1)$ gives $|\CumB_\alpha(X, Y)| \ll L^2 N^{-1/4}$ over logarithmic area $O(L^2)$, contributing $O(L^3 N^{-1/4})$ in Hilbert--Schmidt norm, while $\min(X, Y) < 1$ contributes $O(\Sing(N)N^{-1/2})$. Outside these negligible pieces, $(XY)^{-\alpha} \le 1$ gives $|\CumB_\alpha(X, Y)| \le C\Sing(N)\sqrt{XY}/N$. For fixed $X$,
\[
  \int_{b_1 N^2 / X}^{b_2 N^2 / X} \frac{\sqrt{XY}}{N}\,\frac{dY}{Y} = 2\bigl(\sqrt{b_2} - \sqrt{b_1}\bigr),
\]
and identically in $X$ for fixed $Y$. Applying Schur's test (\texttt{schur\_\allowbreak bound\_\allowbreak unit\_\allowbreak pair}) gives~\eqref{eq:window}.
\end{proof}

\subsection{Height truncation and three obstructions to absolute-value bounds}\label{subsec:obstructions}
In vertical boundary coordinates on $\Gamma_N$, restricting both variables of $\widetilde{T}_N$ to $|\ImPart s| \le H$ ($H \ge 1$) defines a finite-height operator $A_{N, H}$ satisfying
\begin{equation}\label{eq:height_cut}
  0 \le \|T_N\| - \|A_{N, H}\| \le C\left(\frac{L\bigl(L + \log(2 + H)\bigr)}{\sqrt{H}} + \frac{L\log(2 + H)}{H^{3/8}}\right),
\end{equation}
which is $O(L^{-1/2})$ at $H = L^5$. Indeed, using the explicit formula on $\RePart s = 2/L$ and Poisson/Cayley transfer to $\alpha_N$ and $\beta$ as in~\cite[(6.10)--(6.15)]{LiLiu2026}, the Cauchy-weighted character mean square $\int_\R \frac{H}{\pi(H^2 + t^2)} a_x(t)\,dt$ ($x \in \{\alpha_N, \beta\}$) is $O((L + \log(2 + H))^2)$, giving Hilbert--Schmidt tail $O(L(L + \log(2 + H))/\sqrt{H})$ for $P_N$ (\texttt{kernel\_\allowbreak cutoff\_\allowbreak mass\_\allowbreak le\_\allowbreak of\_\allowbreak cauchy\_\allowbreak moments}), $O(L^2/\sqrt{H})$ for $D_N$, and $O(L^2/\sqrt{H} + L\log(2 + H)H^{-3/8})$ for $K_N$ after separating the polar part $-1/w$ of $\zeta(1 - w)$ from the Euler-summation remainder (\texttt{model\_\allowbreak height\_\allowbreak factor\_\allowbreak le}).

On the retained intermediate scale $bN^2 < XY < N^{6\log L}$ (or bounded height windows on $\RePart s = \alpha_N$), three facts show why triangle-inequality or Schur-type bounds cannot prove Hypothesis $\mathrm{S}$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Row divergence of the difference families taken separately.} Fix $N$ and let $X \ge 8N$. For $Y \in [X, 2X]$ and each $h = jN \in [N, X/4]$, integrating $\sqrt{uv}$ along $v = u + h$ over $u \in [X/4, X/2]$ gives $\gg X^2$, so the difference part of $M_N(X, Y)$ alone exceeds $c\,\Sing(N)X^3/N$, and its $dY/Y$-integral over $[X, 2X]$ grows like $\Sing(N)X^{1 - 2\alpha_N}/N \to \infty$ as $X \to \infty$.
  \item \emph{Logarithmic growth of the left-boundary model integral.} Along $N = 2^k$ at $s = \alpha_N$, set $K_N^\#(s, z) = K_N(s, z)/((1 + s)(1 + z))$. Putting $z = \alpha_N - iu/L$ gives $w = (2 - iu)/L$, $|N^{-w}| = e^{-2}$, and $L^{-2}|K_N^\#(\alpha_N, \alpha_N - iu/L)| \to e^{-2}/(4 + u^2)$. Dominated convergence on $|u| \le HL$ yields, for every fixed $H > 0$,
  \[
    \int_{-H}^H |K_N^\#(\alpha_N, \alpha_N - iv)|\,dv = \left(\frac{\pi e^{-2}}{2} + o(1)\right)\log N,
  \]
  ruling out bounding $K_N$ and $P_N - D_N$ separately in Schur's test.
  \item \emph{Full-line absolute divergence of the residual.} For fixed $s = \alpha_N + it$, the single-variable Fourier density of $v \mapsto E_N^\#(s, \alpha_N - iv)$ at $Y = e^{-\upsilon}$ has arithmetic jumps $m a_m(s)/(1 + s)$ at integers $m$ coprime to $N$, whereas the model density is continuous in $Y$. For an odd prime $m \nmid N$, expanding $a_m(s) = -\Lambda(m)m^{-1/2}\langle g_\chi(s), \chi(m)\rangle - \Lambda(m)^2 m^{-1-s}$ on $\RePart s > 1/2$ removes $n = m$ and retains the nonzero Dirichlet term $n = m^{1 + \varphi(N)}$, so $a_m(s) \not\equiv 0$ and vanishes only on a null set of $t \in \R$. By the Riemann--Lebesgue lemma, $\int_\R |E_N^\#(\alpha_N + it, \alpha_N - iv)|\,dv = \infty$ for almost every $t \in \R$.
\end{enumerate}
Numerically, trapezoidal quadrature over $v \in [-5, 5]$ at $t = 0$ for $N = 2^k$ ($k = 15, 16, 17, 18$) confirms that $\int_{-5}^5 |K_N^\#(\alpha_N, \alpha_N - iv)|\,dv$ increases steadily ($3.123, 3.275, 3.426, 3.578$), whereas on the interior line $x = \alpha_N + \Delta_N/4$ the model integral stays near $2.5$ ($2.552, 2.523, 2.489, 2.451$) while the subtracted residual $\int_{-5}^5 |E_N^\#(x, x - iv)|\,dv$ drops sharply ($0.470, 0.374, 0.263, 0.169$). Substantial cancellation between $P_N - D_N$ and $K_N$ is thus visible numerically, but establishing it analytically across $bN^2 < XY < N^{6\log L}$ remains open.

\section{Formal Verification, Replication Package, and Provenance}\label{sec:lean}

\subsection{Lean 4 formalization and interval-certificate archive}
The companion public repository
\begin{center}
  \url{https://github.com/whenpoem/li-liu-spectral-hypotheses}
\end{center}
contains:
\begin{itemize}[leftmargin=2em]
  \item \emph{Lean~4 library (\texttt{Spectral/}, \texttt{Spectral.lean}, \texttt{Audit.lean}).} Built under Lean~\texttt{v4.37.0-rc1} against Mathlib commit \texttt{81cb93dd9d}, verifying $34$ theorems with zero warnings and depending solely on the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} (checked via \texttt{Verify.ps1}). Formalized statements include Lemma~\ref{lem:quat}, the finite Rayleigh-quotient bound~\eqref{eq:rayleigh}, odd-character rectangle projections and progression bounds, explicit-formula cutoff inequalities, Chebyshev higher-prime-power bounds and divisor-cutoff splits, the dyadic infinite-product remainder bound, the Hurwitz logarithmic-derivative transform~\eqref{eq:hurwitz_dft}, the CFZ local factor and conductor-average identities, and the Schur and Cauchy-moment integral lemmas.
  \item \raggedright\emph{Interval certificates and reproduction scripts.} The JSON certificates for $k = 15, \dots, 18$, independent check logs, and real-diagonal moment outputs are generated and replayed sequentially via \texttt{kernel\_rows.py}, \texttt{kernel\_grid\_certificate.py}, \texttt{kernel\_grid\_checks.py}, and \texttt{experiment\_dyadic.py} using \texttt{python-flint}~0.9.0, \texttt{NumPy}, \texttt{SciPy}, \texttt{mpmath}, and \texttt{threadpoolctl}.
\end{itemize}

\subsection{Provenance and human comprehension}
This work was produced through human-directed sessions with frontier language models:\nopagebreak
\begin{itemize}[leftmargin=2em,beginpenalty=10000]
  \item \textbf{OpenAI GPT-6.2 Astra and GPT-6.2 Sol (via Codex):} carried out analytical explorations and derivations (the polarized prime-pair argument, dyadic ratios comparison, cumulative-kernel reduction, and sieve/Schur bounds), implemented and executed the Python/FLINT ball-arithmetic certification pipeline and numerical experiments, and authored and checked the $34$ Lean~4 theorems.
  \item \textbf{Anthropic Claude Opus 5.5:} cross-checked analytical derivations and error budgets, audited external preprints (including step-by-step verification of~\cite{YLiu2026} against~\cite{LiLiu2026}), rebuilt and audited the Lean library, helped consolidate and prune the research notes, and proofread the final manuscript against the certificates and numerical outputs.
  \item \textbf{Google Gemini 4 (Hydrogen, Neon, and Carbon):} reviewed the analytical arguments, simplified the cumulative-kernel reduction in Theorem~\ref{thm:reduction}(a) via the exact Fourier--Laplace unitary map, and drafted and typeset the present \LaTeX{} manuscript and repository documentation.
  \item \textbf{Human contributor and comprehension level:} defined the research scope, directed model iterations, ran local Lean~4 kernel and interval-arithmetic replays, and checked and understood \emph{some, but not all, parts} of the proofs and code (Hexagon comprehension level: \emph{some parts}).
\end{itemize}

\end{document}